\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=29mm,top=27mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem,xcolor,fancyhdr}
\definecolor{ink}{RGB}{22,60,91}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Mingzheng Lu},pdftitle={The modal logic of ccc forcing via strong colorings},
  pdfsubject={Set theory and modal logic},pdfkeywords={ccc forcing, S4, strong colorings, finite support iteration},
  bookmarksnumbered=true]{hyperref}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\siv}{\mathsf{S4}}
\newcommand{\Lc}{\mathsf{ML}^{\ZFC}_{\mathrm{ccc}}}
\newcommand{\Boxc}{\Box_{\mathrm{ccc}}}
\newcommand{\Diamc}{\Diamond_{\mathrm{ccc}}}
\newcommand{\om}{\omega_1}
\newcommand{\otw}{\omega_2}

\newcommand{\cR}{\mathcal R}
\newcommand{\cM}{\mathcal M}
\newcommand{\cI}{\mathcal I}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cA}{\mathcal A}

\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\Add}{\operatorname{Add}}

\newcommand{\res}{\mathrm{Res}}
\newcommand{\finset}[1]{[#1]^{<\omega}}
\newcommand{\rest}{\mathbin{\upharpoonright}}
\newcommand{\st}{\ensuremath{(\ast)}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{\bfseries The modal logic of ccc forcing\\ via strong colorings}
\author{Mingzheng Lu\\[3pt]\small School of Philosophy, Beijing Normal University}
\date{18 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that, if ZFC is consistent, the ZFC-provable propositional principles of ccc forcing are exactly \(\siv\). The substitutions are parameter-free sentences of set theory, and each modality ranges over all set-sized ccc forcings of the current universe. We construct a single ccc extension of \(L\) in which every finite rooted preorder admits a labeling that works throughout all further ccc extensions. The labels use uncountable homogeneous sets for a fixed coloring of pairs of countable ordinals. We adapt Peng's iteration of ccc posets to prescribe which homogeneous sets can coexist and which finite products remain ccc. The main combinatorial step combines two finite families without transversals. To handle a potential counterexample from a forcing of arbitrary size, we record the finite subfamilies of a sequence of conditions that have a common extension.
\end{abstract}

\section{Introduction}\label{sec:intro}

Two ccc extensions of the same universe may make incompatible permanent choices. A Suslin tree can acquire a cofinal branch in one extension and a specializing function in another. This gives a failure of the modal principle \(\Diamond\Box p\to\Box\Diamond p\). To obtain the full upper bound \(\siv\), one needs repeated choices. In particular, an arbitrary intervening ccc forcing must leave the current state somewhere on the intended tree, with every successor of that state still attainable.

Hamkins and L\"owe posed this problem in \cite[Question~36]{HL}, after computing the logic of unrestricted set forcing as \(\mathsf{S4.2}\). Their earlier formulation was a conjecture \cite[Conjecture~35]{HLpre}. For a substitution \(\sigma\) by sentences in the language of set theory, let \(\varphi^\sigma_{\mathrm{ccc}}\) denote the translation that commutes with Boolean connectives and interprets the box by
\[
 \Boxc\theta\ \longleftrightarrow\
 \forall\PP\,\bigl(\PP\text{ is ccc}\ \longrightarrow\
                    \mathbf 1_{\PP}\Vdash_{\PP}\theta\bigr).
\]
We take nonempty set forcings and adjoin a largest condition when necessary. At each occurrence the quantifier and the chain condition are evaluated in the universe where the translated subformula is evaluated. Write
\[
 \Lc=\{\varphi:\text{ for every parameter-free }\sigma,\
                       \ZFC\vdash\varphi^\sigma_{\mathrm{ccc}}\}.
\]

\begin{theorem}\label{thm:main}
If \(\ZFC\) is consistent, then \(\Lc=\siv\).
\end{theorem}

We obtain a uniform version. There is one ccc preparation over \(L\) such that, for each finite rooted preorder with a designated root, a fixed list of parameter-free sentences labels its points in the prepared extension and all its ccc extensions. The preparation is independent of both the frame and the valuation. The conclusion about modal formulas is understood as a scheme, one ordinary forcing assertion for each fixed finite formula.

\paragraph{Previous work.}
Hamkins, Leibman and L\"owe \cite{HLL} obtained an upper bound of \(\mathsf{S4.3}\) and developed the use of control statements for restricted forcing classes. Inamdar \cite[\S5]{Inamdar} obtained the upper bound given by finite pre-spiked Boolean algebras, whose logic is studied further by L\"owe and Xiao \cite{LX}. See also Ya'ar \cite{Yaar} for related forcing classes and Xiao \cite[Chapters~2--3]{Xiao} for the labeling method and a conditional bound using finite partial functions. Our computation concerns provability over \(\ZFC\). The collection of validities at a particular universe can be larger. For example, under \(\mathsf{MA}_{\om}\) the product of any two ccc posets is ccc, giving directedness at that universe.

The set-theoretic starting point is Peng's method of iterating ccc posets while retaining specified finite patterns of a strong coloring \cite{Peng}. We use his idea of recording the matrices allowed between pairs of selected blocks. The preservation argument in Sections~\ref{sec:records}--\ref{sec:preserve} is a version of the argument in \cite[\S3]{Peng}, with full copies of earlier blocks built into the definition of a candidate. The decomposition of matrix restrictions follows the method of \cite[Definition~14 and Lemmas~21--23]{Peng}. The use of finite transversals is motivated by \cite[Lemmas~35--36 and Theorem~37]{Peng}. Numbered references to that paper follow the arXiv version.

\paragraph{The construction.}
We assign one domain of ordinals to each vertex of a countable graph. An uncountable homogeneous set in a domain is a permanent mark. Edges prescribe incompatible marks. We arrange that every finite independent set of vertices whose closed neighborhood is unmarked still has a ccc product of the associated homogeneous-set posets. For a tree, the edges join incomparable nodes. A product for a node and one of its children lets us force the node without accidentally passing it.

The central requirement on a matrix is simultaneous vanishing on a family of rectangles, with one additional entry allowed to be prescribed as \(1\). Section~\ref{sec:rect} proves its transfer to completed blocks. Section~\ref{sec:tasks} constructs the two kinds of forcing used in the iteration. The second uses two groups of blocks so that one group is free of the additional entry. Section~\ref{sec:arbitrary} explains how these finite requirements control extensions by ccc posets of arbitrary size. Appendix~\ref{sec:criterion} gives an exact matrix criterion for the chain condition of a single product.

\section{From homogeneous sets to modal labels}\label{sec:labels}

Write \(q\le p\) when \(q\) is stronger. We use the forcing theorem, the product lemma, the ccc theorem for finite support iterations and the usual facts about nice names as in \cite{Jech}. We often describe a forced assertion by reasoning in a generic extension.

\subsection{The preparation theorem}

Let \((N,\perp)\) be a nonempty countable graph with a symmetric irreflexive edge relation. Fix a partition \((D_t:t\in N)\) of \(\om\) into uncountable sets and a coloring \(\pi:[\om]^2\to 2\). We write \(\pi(\xi,\eta)\) for \(\pi(\{\xi,\eta\})\) when \(\xi\ne\eta\). A set is \emph{homogeneous} if all its pairs have color \(0\). Put
\[
 \begin{aligned}
 B_t&\ \equiv\ \text{there is an uncountable homogeneous subset of }D_t,\\
 H_t&=\{x\in\finset{D_t}:x\text{ is homogeneous}\}.
 \end{aligned}
\]
Order \(H_t\) by reverse inclusion. A vertex \(t\) is \emph{marked} when \(B_t\) holds. For a finite set \(C\subseteq N\), put
\[
 H_C=\prod_{t\in C}H_t,\qquad
 Z_C=C\cup\{v\in N:(\exists t\in C)\ v\perp t\}.
\]
We identify a condition in the product with the union of its coordinates. Two conditions are compatible exactly when their union is a condition. These posets have the same elements and order in every ccc extension, since their conditions are finite sets of old ordinals.

We shall use a coloring with the following property, denoted by \(\mathrm{Pr}_0(\om,2,\omega)\). For finite nonempty sets of ordinals write \(a<b\) if \(\max a<\min b\), and enumerate each set increasingly starting at \(0\). For \(a<b\) of the same size \(n\) write
\[
                 \pi[a,b](i,j)=\pi(a(i),b(j))\qquad(i,j<n).
\]
A \emph{block family} is an uncountable family of nonempty finite subsets of \(\om\) of a fixed size, pairwise separated by \(<\). The property requires that for every such family \(A\) of size-\(n\) blocks and every \(h:n\times n\to 2\), some \(a<b\) in \(A\) satisfy \(\pi[a,b]=h\).

\begin{theorem}[Preparation]\label{thm:prep}
Assume \(\ZFC+V=L\). Fix the graph and partition above, and suppose that \(\pi\) satisfies \(\mathrm{Pr}_0(\om,2,\omega)\). There is a finite support ccc iteration of length \(\otw\) forcing that no vertex is marked and that the following hold in every further ccc extension, including the trivial extension.
\begin{enumerate}[label=\textup{(\Roman*)},ref=\Roman*]
\item\label{it:conflict} The marked vertices form an independent set.
\item\label{it:prod} For every nonempty finite independent \(C\), if no vertex in \(Z_C\) is marked, then \(H_C\) is ccc.
\end{enumerate}
\end{theorem}

We prove Theorem~\ref{thm:prep} in Sections~\ref{sec:records}--\ref{sec:arbitrary}. To see its effect on modal logic, we first isolate a basic fact that will also be used in the construction.

\begin{lemma}\label{lem:hits}
Let \(\QQ\) be ccc and let \((q_\alpha:\alpha\in S)\) be conditions indexed by an uncountable \(S\subseteq\om\). Some condition forces that \(\{\alpha\in S:q_\alpha\in\dot G\}\) is uncountable. In particular, if \(H_t\) is ccc, some condition of \(H_t\) forces \(B_t\).
\end{lemma}
\begin{proof}
Otherwise the displayed name would be forced countable. By ccc it would be bounded by a ground-model countable ordinal, as is seen by taking a maximal antichain deciding a countable bound. A condition \(q_\alpha\) beyond this bound forces its own index into the set. For the last assertion use the singleton conditions of \(H_t\). Directedness makes the generic union homogeneous.
\end{proof}

\subsection{Stopping at a prescribed node}

Let \(M_0\) be the extension in Theorem~\ref{thm:prep}. In this section a world is \(M_0\) or a ccc extension of it. Two-step ccc iterations are ccc, so the conclusions of the theorem apply after any finite sequence of further steps. Each \(B_t\) persists, since the witness remains uncountable.

Consider a finite rooted tree \(T\), with root \(r\) least, in which each nonleaf has at least two children. Suppose that \(T\setminus\{r\}\) forms a component of our graph in the following sense. Within this set the edges are exactly incomparabilities, and there are no edges to vertices outside the set. In a world \(W\) let \(\ell(W)\) be the deepest marked node of \(T\), or \(r\) if there is none. This is well-defined by~\textup{(I)}, and \(\ell\) is nondecreasing along ccc extensions. The label at \(M_0\) is \(r\).

\begin{lemma}[Exact return]\label{lem:stop}
For every world \(W\) and every \(t\ge\ell(W)\) there is a ccc extension of \(W\) with label exactly \(t\).
\end{lemma}
\begin{proof}
Use the trivial extension in case of equality. Otherwise all marks in this tree are strict ancestors of \(t\). Thus \(Z_{\{t\}}\) is unmarked and \(H_t\) is ccc by~\textup{(II)}. By Lemma~\ref{lem:hits} force with \(H_t\) below a condition forcing \(B_t\).

Suppose a strict descendant \(v\) of \(t\) is marked in the resulting world. Choose a child \(u\) of \(t\) off the path to \(v\), so \(u\perp v\). Already in \(W\), the set \(Z_{\{t,u\}}\) was unmarked. Hence \(H_t\times H_u\) was ccc. It follows that \(H_t\) forces the ground-model \(H_u\) to be ccc. Indeed, a name for an \(\om\)-antichain below a condition would yield an antichain in the product by deciding each entry separately. This conclusion holds also below our chosen condition.

We can now apply Lemma~\ref{lem:hits} to \(H_u\) in the new world. This would produce a further ccc extension with both \(u\) and \(v\) marked, contrary to~\textup{(I)}. Thus no strict descendant was marked. Any node incomparable with \(t\) is excluded by~\textup{(I)} as well.
\end{proof}

\subsection{One preparation for all finite frames}

Take a recursive list of the finite numbered rooted trees with at least two children at each nonleaf. Use their disjoint sets of nonroot nodes as \(N\), enumerated by \(\omega\), and put edges only between incomparable nodes of the same tree. For example, the \(k\)-th domain can consist of the ordinals \(\lambda+k\) where \(\lambda=0\) or \(\lambda\) is a limit ordinal. Use the \(<_L\)-least coloring satisfying the strong coloring property \emph{in \(L\)}. Its existence is proved in Lemma~\ref{lem:ch}. All forcings under discussion preserve \(\om^L=\om\) and leave \(L\) unchanged. Each \(B_t\) therefore has a parameter-free definition, using a numeral for the index of \(t\). Only the coloring and domains are computed in \(L\). The homogeneous set is sought in the current universe.

A \emph{labeling} of a finite preorder \((F,\le_F)\) consists of sentences \(\lambda_w\) for \(w\in F\) which, throughout the ccc extensions under consideration, satisfy
\begin{enumerate}[label=\textup{(\alph*)}]
\item exactly one \(\lambda_w\) holds,
\item whenever \(\lambda_w\) holds, \(\Diamc\lambda_v\) holds exactly for \(v\) with \(w\le_F v\).
\end{enumerate}
For our trees these sentences are
\[
 \lambda_r=\bigwedge_{u\in T\setminus\{r\}}\neg B_u,\qquad
 \lambda_t=B_t\land\bigwedge_{v>t}\neg B_v\quad(t\ne r).
\]
Lemma~\ref{lem:stop} supplies the nontrivial direction of (b). A singleton tree uses the tautology. A tree with unary branching is covered by one on our list. Working up from the leaves, duplicate the entire child subtree at every node with just one child. Forgetting the copy indices gives a monotone surjection with the back property that every successor of the image has a successor preimage above the given point. Taking disjunctions over fibers gives the required labeling of the original tree.

\begin{lemma}\label{lem:switch}
In any world, the finite remainder of the aleph index of the continuum can be assigned any prescribed natural number by ccc forcing that leaves all marks unchanged.
\end{lemma}
\begin{proof}
Write \(2^{\aleph_0}=\aleph_{\lambda+k}\) where \(\lambda\) is zero or limit and \(k<\omega\). To obtain remainder \(j\), let \(\rho=\beth_{\om}\) in the current universe and take \(\kappa=\rho^{+j}\), with \(\rho^{+0}=\rho\). The strong limit \(\rho\) has cofinality \(\om\) and limit aleph index. Every countable sequence in \(\rho\) is bounded, and for each infinite \(\mu<\rho\) we have \(\mu^{\aleph_0}\le 2^\mu<\rho\). Thus \(\rho^{\aleph_0}=\rho\). The same equality holds at each finite successor by counting bounded sequences again. The forcing \(\Add(\omega,\kappa)\) of finite partial functions from \(\kappa\times\omega\) to \(2\) makes the continuum \(\kappa\), by the coordinate reals and the count of nice names.

This forcing is Knaster by the \(\Delta\)-system lemma. If a condition forced a new witness to a previously false \(B_t\), choose \(\om\) distinct old points and conditions below it forcing the respective points into that witness. An uncountable pairwise compatible subsequence would give an uncountable homogeneous set in the old world. Existing marks persist.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:prep}]
After the common preparation just described, apply Lemma~\ref{lem:switch} once with \(j=0\) and denote the resulting world by \(M\). Every tree starts at its root there. Let \(F\) be a finite rooted preorder, with distinguished point \(w_0\) below all its points. Identify mutually accessible points to get a partial order of clusters. The tree of all strictly increasing finite chains of clusters starting at the root cluster, ordered by end extension, maps to the quotient by taking last elements. This map is monotone and has the back property, since any strictly larger cluster can be appended. Hence the quotient is labeled by disjunctions over the appropriate tree nodes.

Choose a common positive multiple \(m\) of the cluster sizes. For each cluster \(U\) fix a surjection from the residues modulo \(m\) onto \(U\), sending \(0\) to \(w_0\) in the initial cluster. Refine its label by the residue of the finite remainder in Lemma~\ref{lem:switch}. Every desired point of a successor cluster can be reached by first reaching that cluster and then adjusting the residue. This gives a labeling of \(F\) starting at \(w_0\). All finite coding choices can be written into the sentences as numerals.

If \(\varphi\notin\siv\), the finite model property of \(\siv\) gives a finite reflexive transitive countermodel \cite{CZ}. Restrict to the submodel generated by a point \(w_0\) refuting \(\varphi\). For each variable \(p\) substitute the disjunction of the labels of points satisfying \(p\), with the empty disjunction interpreted as false. By induction on subformulas, the translation at every world agrees with the countermodel at the unique labeled point. For the box, monotonicity gives one implication and the back property gives the other. In particular \(M\models\neg\varphi^\sigma_{\mathrm{ccc}}\).

For each fixed countermodel this argument in \(\ZFC+V=L\) proves that a set forcing forces the negated instance. By constructibility and the forcing theorem, consistency of \(\ZFC\) implies consistency of \(\ZFC+\neg\varphi^\sigma_{\mathrm{ccc}}\). This reasoning uses no assumption of a transitive model. Conversely, the trivial forcing gives reflexivity and two-step ccc iteration gives transitivity. Normality and necessitation for theorems follow from the forcing theorem, proving \(\siv\subseteq\Lc\).
\end{proof}

\section{Records of allowed matrices}\label{sec:records}

We now prove the preparation theorem. Fix the graph, the partition and the coloring from its statement. The following direct construction explains our choice of the initial universe.

\begin{lemma}\label{lem:ch}
CH implies \(\mathrm{Pr}_0(\om,2,\omega)\).
\end{lemma}
\begin{proof}
By CH enumerate all countably infinite sequences of separated, increasing blocks of a common positive size as \((A_\xi:\xi<\om)\), allowing the size to depend on \(\xi\). Construct the columns of \(\pi\) successively. At stage \(\beta\) consider every \(\xi<\beta\) with \(\bigcup A_\xi\subseteq\beta\). For each finite \(z\subseteq\beta\) and each prescribed pattern of colors from an \(n\)-block to the points of \(z\), take the subfamily of \(A_\xi\) consisting of blocks below every point of \(z\) that realize this pattern. Here \(n\) is the block size in \(A_\xi\). This subfamily is already determined by columns below \(\beta\).

On each infinite such subfamily require that every vector in \(2^n\) occur infinitely often as the column to \(\beta\). List these countably many requirements with infinite repetition. At a finite step only finitely many points of the new column have been assigned, so a fresh block exists. Fill the remaining entries arbitrarily.

Given an uncountable block family, let \(A_\xi\) enumerate its first \(\omega\) blocks and take a later block \(b\) with minimum above \(\xi\) and \(\sup\bigcup A_\xi\). Prescribe the columns of the target matrix successively at the points of \(b\). At each step infinitely many members of \(A_\xi\) realize all columns considered so far. Any surviving member works.
\end{proof}

\subsection{Columns and copies}

For a block family \(A\) let \(n_A\) be its block size and let \(A_i=\{a(i):a\in A\}\) for \(i<n_A\). For a set \(I\) of positions write \(a[I]\) for the corresponding subblock. For position sets \(I,J\) of equal size let \(h[I,J]\) be the corresponding submatrix, reindexed in increasing order on each side. The type of a block records the domain of each position and the colors of all internal pairs. There are countably many types. We call a family \emph{uniform} if its type is constant.

For an uncountable \(X\subseteq\om\) write \(X(\xi)\) for its increasing enumeration. Say \(Y\) is \emph{later than} \(X\) if \(Y\subseteq X\) and \(Y(\xi)>X(\xi)\) for every \(\xi<\om\). Such inclusion is strict. We include the virtual column \(\om\), with no matrix requirement.

\begin{definition}\label{def:records}
A record consists of a uniform block family \(F\) and a nonempty set \(R_F\subseteq 2^{n_F\times n_F}\). A system \(\cR\) is a sequence of records in the order in which they were added. It satisfies the following conditions.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item Each column is later than the virtual column. For \(F\) earlier than \(G\), each \(G_j\) either has countable intersection with \(F_i\) or is later than \(F_i\), for every \(i,j\).
\item Suppose \(F\) precedes \(G\). If some \(G_j\) is contained in some \(F_i\), then there is a fixed list \(\cI_F(G)\) of pairwise disjoint position sets of size \(n_F\) such that for every \(g\in G\)
\[
 g\cap\bigcup F=\bigcup_{I\in\cI_F(G)}g[I],
 \qquad g[I]\in F\quad(I\in\cI_F(G)).
\]
For each ordered pair \(I,J\in\cI_F(G)\), including \(I=J\), every \(h\in R_G\) satisfies \(h[I,J]\in R_F\).
\item For \(f<f'\) in \(F\), we have \(\pi[f,f']\in R_F\).
\end{enumerate}
\end{definition}

A \emph{candidate} \(A\) is a block family satisfying the column and copy conditions for a new family added after all the records, without a choice of allowed matrices or a uniformity requirement. Precisely, it satisfies (R1) and the first part of (R2) relative to every earlier family. A record \(F\) is \emph{relevant} to \(A\) if some \(A_j\) meets some \(F_i\) uncountably. Then \(A_j\subseteq F_i\). The list \(\cI_F(A)\) is unique, since each point of \(\bigcup F\) belongs to just one \(F\)-block. For irrelevant records take the list empty. Define
\begin{equation}\label{eq:allowed}
 \cM(A)=\{h\in 2^{n_A\times n_A}:
    h[I,J]\in R_F\text{ for all }F\text{ and all }I,J\in\cI_F(A)\}.
\end{equation}
Actual crossings of \(A\) belong to \(\cM(A)\) by (R3). An uncountable subfamily retains candidacy, its relevant records and all their copy lists. Indeed, an increasing enumeration of a subsequence can only move its entries forward. Our invariant is
\begin{equation}\label{eq:res}
   (\res)\qquad
   \cM(A)=\{\pi[a,b]:a,b\in A,\ a<b\}
   \quad\text{for every candidate }A.
\end{equation}
This holds initially by the strong coloring property.

\begin{lemma}\label{lem:finite}
Only finitely many columns contain a given uncountable set. In particular, each candidate has only finitely many relevant records, with no bound assumed on the size of \(\cR\).
\end{lemma}
\begin{proof}
Columns containing that set are comparable by inclusion. Distinct columns are distinct as sets, and their first elements strictly increase as the columns shrink. Infinitely many would yield a strictly descending sequence under inclusion by taking successive least first elements. For a fixed point in their intersection its index in each successive column would be strictly smaller, by (R1). This is impossible. Apply the result to each of the finitely many candidate columns.
\end{proof}

\subsection{Completing a family of blocks}

\begin{lemma}[Completion]\label{lem:complete}
Suppose \(\cR\) has at most \(\om\) records. Given a block family \((x_\alpha:\alpha<\om)\) in increasing order, there are an uncountable \(\Gamma\subseteq\om\), a uniform candidate \((a_\alpha:\alpha\in\Gamma)\) in increasing order and a fixed set \(L_0\) of positions with \(a_\alpha[L_0]=x_\alpha\). Moreover, for every uncountable \(\Gamma'\subseteq\Gamma\) and every candidate \((b_\alpha:\alpha\in\Gamma')\) with \(x_\alpha\subseteq b_\alpha\), one has \(a_\alpha\subseteq b_\alpha\) for each \(\alpha\in\Gamma'\).
\end{lemma}

\begin{proof}
\emph{Choosing a column.}
Given an uncountable set \(X\subseteq\om\), choose a column \(U\), possibly virtual, such that removing any countable family of proper subcolumns from \(X\cap U\) leaves an uncountable set. If no such \(U\) existed, start at the virtual column and, at each node, choose countably many proper subcolumns covering \(X\) in that node except for countably many points. Continue through all finite levels. A point of \(X\) outside the union of the countably many exceptional sets would belong to a descending sequence of columns, contradicting the index argument of Lemma~\ref{lem:finite}.

Index the proper subcolumns of \(U\) by distinct ordinals below \(\om\). Recursively choose increasing \(y_\xi\in X\cap U\) avoiding all subcolumns with index at most \(\xi\). This is possible since each initial segment is countable. The range \(Y\) satisfies
\begin{equation}\label{eq:thin}
   Y\subseteq U,\qquad |Y\cap V|\le\aleph_0
       \quad\text{for every proper subcolumn }V\text{ of }U .
\end{equation}
It follows from (R1) that \(Y\) meets an old column \(W\) uncountably exactly when \(U\subseteq W\). This remains true on any uncountable subset of \(Y\).

\emph{Transporting to the other positions.}
Suppose \(U=F_i\) and let \(\tau_{ij}:F_i\to F_j\) send \(f(i)\) to \(f(j)\) in the same block. For any proper subcolumn \(G_k\) of \(F_j\), the record \(G\) is later than \(F\). By (R2) there is a fixed \(P\in\cI_F(G)\) with \(P(j)=k\), where \(P(j)\) denotes its \(j\)-th position. This follows by locating \(g(k)\) in its unique \(F\)-block and using disjointness of the \(F\)-columns. Hence
\[
                   \tau_{ji}[G_k]=G_{P(i)}\subsetneq F_i .
\]
The inclusion is strict by (R1). Therefore \(\tau_{ij}[Y]\) satisfies \eqref{eq:thin} relative to \(F_j\).

\emph{Completing the rows.}
Apply the first step successively to the finitely many coordinate sequences of the original blocks, thinning the common index set each time. Each coordinate is now assigned a column \(U\). If \(U=F_i\), include the entire \(F\)-block containing that coordinate. For the virtual column keep just the coordinate itself. Take the union of these finite contributions in each row.

Before merging repetitions, give every contributed position a separate index \(l\). Its value \(z_l(\alpha)\) is injective in \(\alpha\) and its range satisfies \eqref{eq:thin} relative to an assigned column \(W_l\), by the transport just proved. Thus only countably many rows contain any point below a given countable bound. Recursively thin in increasing order of the original indices until whole rows are separated. Thin again to fix the order and coincidences among the finitely many contributions. This fixes their positions in the union, including the positions of the original block.

\emph{Accounting for every old copy.}
Let \(\cF\) consist of the records \(F\) for which \(W_l\subseteq F_j\) for some \(l,j\). This set is finite by Lemma~\ref{lem:finite}. For each fixed \(F\notin\cF\), only countably many rows meet \(\bigcup F\), by \eqref{eq:thin} and (R1). For \(F\in\cF\), discard all rows on which \(z_l(\alpha)\in F_j\) despite \(W_l\not\subseteq F_j\). There are just finitely many of these countable exceptional sets.

Every remaining intersection with a relevant \(F\) now comes from a column contained in an \(F_j\). In case of equality the contribution already includes the whole \(F\)-block. In case of proper inclusion the contribution is an entire block of a later record, so (R2) includes the required \(F\)-block in fixed positions. The fixed order and equality pattern of the contributions gives fixed positions in the union. Removing duplicate copies gives the exact intersection in (R2), since any two \(F\)-blocks meeting at a point coincide.

\emph{Strict displacement and minimality.}
Renumber the surviving rows increasingly by \(\om\) and retain the rows numbered \(\xi+1\) for \(\xi<\om\). For a column \(Z\subseteq U\) before this step, the new entry at \(\xi\) is \(Z(\xi+1)\ge U(\xi+1)>U(\xi)\), also for virtual \(U\). This ensures (R1). Thin once more to a fixed internal type. For minimality, any original coordinate that caused an \(F\)-block to be included gives uncountably many points of \(\bigcup F\) on \(\Gamma'\). Thus \(F\) is relevant to the other candidate, which must contain the same unique \(F\)-block in each row.
\end{proof}

\subsection{Concatenation and overlapping restrictions}

\begin{lemma}[Concatenation]\label{lem:grid}
Suppose \(A\) is a candidate. Concatenate \(d\ge1\) increasingly ordered members of \(A\) in each row to form an uncountable separated family \(B\). Then \(B\) is a candidate and
\begin{equation}\label{eq:grid}
 h\in\cM(B)\quad\Longleftrightarrow\quad
   h_{ij}\in\cM(A)\quad\text{for all }i,j<d,
\end{equation}
where \(h_{ij}\) denotes the crossing of the \(i\)-th constituent on the left with the \(j\)-th on the right.
\end{lemma}
\begin{proof}
Each constituent runs through an uncountable subfamily of \(A\). This gives the column conditions and the same relevant records. For each such record \(F\), the lists from the constituents together cover the intersection with \(\bigcup F\). Every \(F\)-block meeting a constituent at one of these points is the unique copy already listed there. Thus no copy straddles two constituents. Taking all ordered pairs of copies gives precisely \eqref{eq:grid}.
\end{proof}

For a candidate \(A\) let \(\cE(A)\) consist of the triples \((F,I,J)\) with \(I,J\in\cI_F(A)\). Their supports are the rectangles \(I\times J\). Write
\[
 (F,I,J)\prec(G,K,L)
 \quad\Longleftrightarrow\quad
 F\text{ precedes }G,\quad I\subseteq K,\quad J\subseteq L.
\]
Both inclusions allow equality. The record in a triple is essential since a later record can impose a stronger restriction on the same support.

\begin{lemma}[Independent rectangles]\label{lem:max}
Distinct maximal triples have disjoint supports. A matrix belongs to \(\cM(A)\) exactly when it satisfies the restrictions on these triples. Consequently one can choose an arbitrary member of the corresponding \(R_F\) on each maximal rectangle independently, and fill the remaining cells arbitrarily.
\end{lemma}
\begin{proof}
Consider two triples with intersecting supports. If their records coincide, the row copies meet and are equal by uniqueness. The column copies are equal for the same reason. Otherwise suppose \(F\) precedes \(G\). Write \(I(i)=K(k)\) at a common row position. The corresponding column of \(A\) is an uncountable subset of \(F_i\cap G_k\), so \(G_k\subsetneq F_i\). There is a \(P\in\cI_F(G)\) with \(P(i)=k\). In each \(a\in A\), the two \(F\)-blocks \(a[I]\) and \(a[K[P]]\) share a point. Hence \(I=K[P]\). Similarly \(J=L[Q]\) for some \(Q\in\cI_F(G)\). Thus the triples are comparable and (R2) gives
\[
       h[K,L]\in R_G\quad\Longrightarrow\quad
       h[I,J]=h[K,L][P,Q]\in R_F .
\]
The set of triples is finite by Lemma~\ref{lem:finite}. Each triple lies below or equals a maximal one, proving all the assertions.
\end{proof}

\begin{example}\label{ex:equal}
For blocks of size two, consider a first record allowing every matrix and a later subfamily allowing only matrices with at most one zero. On a further candidate subfamily the restrictions of both records occupy the full square. The matrix
\(\left(\begin{smallmatrix}0&0\\1&1\end{smallmatrix}\right)\)
passes the first test and fails the second. Ordering only by proper containment of supports would lose the comparison. The extra condition on the later record is compatible with the rectangle requirement of Section~\ref{sec:rect} for a pair of internal color \(1\) in a single domain.
\end{example}

\section{Preserving matrix realization}\label{sec:preserve}

Assume \((\res)\) in the current universe. For a uniform candidate \(A\) and a nonempty \(H\subseteq\cM(A)\), define
\[
 P(A,H)=\{p\in\finset{A}:\pi[a,b]\in H
                    \text{ whenever }a<b\text{ belong to }p\},
\]
ordered by reverse inclusion. A generic filter selects a subfamily \(A^*=\bigcup G\) of \(A\).

\begin{lemma}\label{lem:one}
The forcing \(P(A,H)\) is ccc. A restriction below a condition forces \(A^*\) to be uncountable, and then \((A^*,H)\) can be appended as a record.
\end{lemma}
\begin{proof}
Thin an uncountable family of conditions to a \(\Delta\)-system with fixed petal size \(d\). If \(d=0\) there is nothing to prove. The petals are disjoint as sets of \(A\)-blocks. Since the blocks of \(A\) are separated, we can recursively thin until the unions of successive petals are separated. They form a candidate by Lemma~\ref{lem:grid}. Fix \(h\in H\) and use it on all \(d^2\) ordered constituent pairs. By \eqref{eq:grid} this matrix is allowed. By \((\res)\) two petals realize it. Their conditions have a common extension given by their union, as the common root was already compatible with each petal.

Apply Lemma~\ref{lem:hits} to the singleton conditions to obtain the desired restriction. The old column comparisons and copy lists are preserved by ccc, and passing to the uncountable \(A^*\) preserves them as well. Membership in \(H\) gives (R2) by \eqref{eq:allowed}, and directedness gives (R3).
\end{proof}

In the rest of the paper a selection by \(P(A,H)\) always uses such a restriction. The next lemma extracts a ground-model candidate without changing any of its rows.

\begin{lemma}[Reflection]\label{lem:reflect}
Let \(\cR\) be a ground-model system of records, let \(\QQ\) be ccc, and let \(p\in\QQ\) force that \(\dot B\) is a candidate and \(f\) is allowed for it. Here \(f\) is fixed in the ground model and the system in the extension may have additional records after \(\cR\). Suppose that for \(\alpha\) in an uncountable subset of \(\om\) there are conditions \(p_\alpha\le p\) and separated ground-model blocks \(b_\alpha\) with \(p_\alpha\Vdash b_\alpha\in\dot B\). Then on some ground-model uncountable set of indices the \(b_\alpha\)'s form a candidate for \(\cR\) allowing \(f\).
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:hits} below \(p\), choose \(q\le p\) forcing uncountably many \(p_\alpha\)'s into the generic filter. By Lemma~\ref{lem:finite} only finitely many old records are relevant to \(\dot B\). Strengthen \(q\) to decide their set \(\cF\) and all their position lists. These data are finite sets of ground-model objects. The assertion concerning uncountably many hits is preserved.

Let \(S\) consist of the indices for which \(p_\alpha\) is compatible with \(q\). It is uncountable, since \(q\) forces that all hits have indices in \(S\). For each \(\alpha\in S\) choose \(r_\alpha\le q,p_\alpha\). For \(F\in\cF\), the exact intersection of \(b_\alpha\) with \(\bigcup F\) in the decided positions and the corresponding restrictions of \(f\) are forced by \(r_\alpha\). They are facts about ground-model objects, so hold already for each of these rows.

Fix \(F\in\cR\setminus\cF\). If uncountably many of the retained rows met \(\bigcup F\), apply Lemma~\ref{lem:hits} to their \(r_\alpha\)'s below \(q\). In the resulting extension uncountably many separated members of \(\dot B\) would meet \(\bigcup F\). Finitely many pairs of positions suffice to describe the intersections, making \(F\) relevant, a contradiction. This argument bounds the exceptional rows separately for each such \(F\).

For \(F\in\cF\) the fixed copy lists give containment of each participating column in the corresponding old column and exclude all other intersections with that record. Take the successor-index subsequence as at the end of Lemma~\ref{lem:complete}. This gives the strict inequalities and preserves the restrictions of \(f\). The retained rows are still paired with the original \(p_\alpha\)'s.
\end{proof}

\begin{proposition}[Successor step]\label{prop:succ}
A selection by \(P(A,H)\), with the new record \((A^*,H)\), preserves \((\res)\).
\end{proposition}
\begin{proof}
Otherwise strengthen a condition \(p\) to force a counterexample \(\dot B,f\), deciding its block size and \(f\). Recursively choose \(p_\alpha\le p\) and increasing separated \(b_\alpha\) with \(p_\alpha\Vdash b_\alpha\in\dot B\). At a countable stage all earlier blocks lie below an old countable bound. The condition \(p\) forces that a whole member of \(\dot B\) lies beyond it, and a strengthening decides such a finite set.

Take a \(\Delta\)-system of the \(p_\alpha\)'s with root \(p_*\), permitting empty petals if a condition repeats uncountably often. Discard the finitely many rows meeting \(\bigcup p_*\) in their \(b_\alpha\) part. Write each petal increasingly as \(e_{\alpha,0},\ldots,e_{\alpha,d-1}\) with \(d\) fixed, and put
\[
              c_\alpha=b_\alpha\cup\bigcup_{i<d} e_{\alpha,i}.
\]
Each point occurs in at most one \(b_\alpha\) and at most one petal. We can therefore thin to separated \(c_\alpha\)'s of a common size with fixed positions \(L_0,E_0,\ldots,E_{d-1}\) for \(b_\alpha,e_{\alpha,0},\ldots,e_{\alpha,d-1}\), respectively. The \(E_i\)'s are disjoint, but \(L_0\) can meet them.

\emph{Old records.}
By Lemma~\ref{lem:reflect} thin so that the \(b_\alpha\)'s form an old candidate allowing \(f\). For each \(i<d\) the \(e_{\alpha,i}\)'s form an uncountable subfamily of \(A\). Call these \(d+1\) families the constituents. Take the finite union \(\cF\) of their sets of relevant old records. For each \(F\in\cF\) and each constituent to which it is irrelevant, remove the countably many rows where that constituent meets \(\bigcup F\). For every other constituent this intersection consists of its fixed complete copies. Consequently an old \(F\)-copy in the combined row which meets any constituent must lie entirely in it, by uniqueness. Its position set \(I\) satisfies
\begin{equation}\label{eq:whole}
  I\subseteq P\quad\text{or}\quad I\cap P=\varnothing
             \qquad(P\in\{L_0,E_0,\ldots,E_{d-1}\}).
\end{equation}
The union of the copy lists with duplicates removed gives exact lists on the combined rows. Each record outside \(\cF\) meets only countably many combined rows. Passing to successor indices gives an old candidate \((c_\alpha)\).

\emph{The new record.}
Apply Lemma~\ref{lem:hits} to the retained \(p_\alpha\)'s. In an extension with uncountably many hits we have \(b_\alpha\in\dot B[G]\) and \(e_{\alpha,i}\in A^*\) on every hit. If \(E_i\) meets \(L_0\), a fixed common position gives uncountable intersection of two columns, so \(A^*\) is relevant to \(\dot B[G]\). The unique \(A^*\)-block through the point is \(e_{\alpha,i}\), hence \(E_i\subseteq L_0\). Moreover, for any \(E_i,E_j\subseteq L_0\), their positions within \(L_0\) occur on the decided rows as complete \(A^*\)-copies. The exact copy list for \(\dot B[G]\) must contain these positions. Therefore the restriction of \(f\) to this ordered pair belongs to \(H\), including the case \(i=j\). Both conclusions concern only fixed position sets, \(f\) and \(H\), and thus hold in the ground model.

\emph{Combining the matrices.}
Put \(f\) on \(L_0\times L_0\) in its natural indexing. On \(E_i\times E_j\) use any matrix in \(H\), retaining the values of \(f\) when both sets are inside \(L_0\). These prescriptions agree by the preceding paragraph. Fill all other cells from one actual crossing of two combined rows. Call the resulting matrix \(g\).

By \eqref{eq:whole}, every old restriction meeting a prescribed rectangle is wholly inside it. Inside \(L_0\times L_0\) it holds because \(f\) is allowed on the reflected family. Inside \(E_i\times E_j\) the copies come from the fixed lists of \(A\), so it holds because \(H\subseteq\cM(A)\). A restriction meeting no prescribed rectangle holds by (R3) for the actual crossing used to fill the rest. Thus \(g\) is allowed.

Old \((\res)\) now gives \(c_\alpha<c_\beta\) realizing \(g\). Every cross pair of petal blocks has its matrix in \(H\). Their common root is already compatible with both petals, so \(p_\alpha\cup p_\beta\) is a condition. It forces \(b_\alpha,b_\beta\in\dot B\) with crossing \(f\), the desired contradiction.
\end{proof}

\begin{proposition}[Limit step]\label{prop:limit}
In a finite support iteration of ccc selections and trivial steps, take the union of the earlier record sequences at limits. If \((\res)\) holds at all stages below a limit \(\nu\), it holds at \(\nu\).
\end{proposition}
\begin{proof}
The iteration is ccc. For the structural requirements on any two records, work at a stage containing both, and use preservation of \(\om\). Suppose \(p\in\PP_\nu\) forces a counterexample \(\dot B,f\). Decide \(f\) and choose \(p_\alpha,b_\alpha\) as in the successor proof. Take a \(\Delta\)-system of the finite supports and choose \(\delta<\nu\) above the common root and the support of \(p\).

By Lemma~\ref{lem:hits} we can work in an extension by \(G_\delta\) where
\[
 S=\{\alpha:p_\alpha\rest\delta\in G_\delta\}
\]
is uncountable and \(p\in G_\delta\). In the ccc quotient \(\PP_\nu/G_\delta\) the original conditions indexed by \(S\) are pairwise compatible. Indeed, for any two choose \(s\in G_\delta\) below both initial segments. Combine \(s\) with their disjoint tails. At each tail coordinate the new initial segment extends the initial segment of the condition providing the name there, and so forces the name to be a legal condition. This argument allows dependencies of names on earlier coordinates.

In \(V[G_\delta]\), apply Lemma~\ref{lem:reflect} to this quotient and the old system at \(\delta\). The reflected family admits \(f\), so \((\res)\) at \(\delta\) supplies two rows realizing it. The corresponding original conditions are compatible in the quotient and force both rows into \(\dot B\), a contradiction. Only the finite root had to be bounded in advance, so the argument includes limits of countable cofinality.
\end{proof}

\section{Simultaneous zero rectangles}\label{sec:rect}

Fix a uniform block family \(A\) and a set \(R\) of matrices of its size. Say that a set of positions \(I\) is \emph{good for \(v\)} if \(a[I]\) is a homogeneous subset of \(D_v\) for all \(a\in A\). By uniformity one row suffices to check this. We impose the following requirement on \((A,R)\).

\begin{definition}\label{def:star}
For every finite independent \(D\subseteq N\), choose two sets \(I_v,J_v\) good for \(v\), for each \(v\in D\), and put
\[
                         U=\bigcup_{v\in D}I_v\times J_v .
\]
Given also a set \(E\subseteq n_A^2\setminus U\) of size at most one, require
\begin{equation*}
   \text{some }h\in R\text{ satisfies }\quad
   h\rest U\equiv 0,\qquad h\rest E\equiv 1. \tag{\ensuremath{\ast}}
\end{equation*}
The set \(D\), either side of a rectangle, and \(E\) may be empty. We say that \((A,R)\) satisfies \st\ if it meets all these requests.
\end{definition}

In particular \st\ entails \(R\ne\varnothing\). The two sides of a rectangle are specified separately, because they may be pulled back along different copies of a record.

\begin{lemma}[Transfer to candidates]\label{lem:transfer}
If every record satisfies \st, then \((A,\cM(A))\) satisfies \st\ for every uniform candidate \(A\).
\end{lemma}
\begin{proof}
Fix a request \(D,(I_v,J_v)_{v\in D},E\). On a maximal triple \((F,K,L)\) of \(\cE(A)\) define
\[
    P_v=\{i:K(i)\in I_v\},\qquad Q_v=\{j:L(j)\in J_v\}.
\]
The sets \(P_v,Q_v\) are good for \(v\) in \(F\), as witnessed by \(a[K]\) and \(a[L]\) respectively, using uniformity of \(F\). We have
\[
       \{(i,j):(K(i),L(j))\in U\}
                     =\bigcup_{v\in D}P_v\times Q_v .
\]
The inverse image of \(E\) has at most one cell and misses this union. Apply \st\ to \(F\) with the pulled-back request. Lemma~\ref{lem:max} allows these choices on all maximal rectangles at once. On the remaining cells use \(0\) except for any prescribed \(1\).
\end{proof}

\begin{proposition}\label{prop:transfer}
Suppose \((\res)\) holds and there are at most \(\om\) records. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every record satisfies \st.
\item Every uniform candidate with its allowed matrices satisfies \st.
\item Every uniform block family with its actual crossing matrices satisfies \st.
\end{enumerate}
\end{proposition}
\begin{proof}
The first implication is Lemma~\ref{lem:transfer}. Given a family in (iii), complete it by Lemma~\ref{lem:complete}. Send the two sides of every rectangle and the extra cell into the fixed original positions of the completion. This injection preserves disjointness of the extra cell from the zero area. Apply (ii) and \((\res)\), then restrict the resulting actual crossing to the original positions. Finally (iii) applied to a record yields (i) by (R3).
\end{proof}

\begin{corollary}\label{cor:ground}
If \textup{(iii)} holds, no vertex is marked and every \(H_C\) for finite independent \(C\) is ccc.
\end{corollary}
\begin{proof}
An uncountable homogeneous subset of a domain gives a family of singletons. Taking \(D=\varnothing\) and prescribing its only cell to be \(1\) gives a contradiction. For an alleged uncountable antichain in \(H_C\), thin to a \(\Delta\)-system with nonempty equal-sized petals. Thin the petals to a separated family of constant type. For each \(v\in C\) use all positions in \(D_v\) on both sides. An actual matrix zero on these rectangles makes the two petals compatible. The common root can be restored since it is compatible with each petal separately.
\end{proof}

We shall maintain (i) throughout the iteration. At the final stage we shall use (iii) by reflecting each individual family to a proper initial stage. This distinction matters because completion uses the bound on the number of records.

\section{Two kinds of requirements}\label{sec:tasks}

Work at a proper stage of the iteration, where there are at most \(\om\) records, \((\res)\) holds and every record satisfies \st. Each requirement has among its inputs a family
\[
                  K\subseteq\finset{\om}
\]
that is hereditary under subsets, contains every singleton, and is ccc in the reverse inclusion order. Compatibility in \(K\) is equivalent to membership of the union. We will either preserve a witness for later use or make \(K\) fail the ccc. An uncountable antichain we produce in \(K\) persists under further ccc forcing, since the family \(K\) is fixed and the test by finite unions is absolute.

\subsection{Incompatible marks}\label{sub:one}

The input consists of \(s\perp t\), the family \(K\), and separated pairs \(x_\alpha=\{\xi_\alpha,\eta_\alpha\}\) for \(\alpha<\om\), with \(\xi_\alpha\in D_s\) and \(\eta_\alpha\in D_t\). We require, for distinct \(\alpha,\beta\),
\begin{equation}\label{eq:conflict}
 \{\alpha,\beta\}\in K\quad\Longrightarrow\quad
 \pi(\xi_\alpha,\xi_\beta)=\pi(\eta_\alpha,\eta_\beta)=0.
\end{equation}
Complete the pairs by Lemma~\ref{lem:complete} to a uniform candidate \(A=(a_\alpha:\alpha\in\Gamma)\). Let \(x,y\) be the positions of \(\xi_\alpha,\eta_\alpha\) in \(a_\alpha\). On every uncountable tail of \(\Gamma\) there are two compatible singleton conditions in \(K\). Recursively take \(\om\) separated pairs \(\alpha_0<\alpha_1\) with \(\{\alpha_0,\alpha_1\}\in K\). Concatenate the two corresponding \(A\)-blocks and thin to a uniform family \(B\), a candidate by Lemma~\ref{lem:grid}.

For a crossing of two \(B\)-blocks write \(h_{ij}\) for its \(A\)-sized pieces. The selection uses the subset of \(\cM(B)\) given by
\begin{equation}\label{eq:taskone}
 H=\{h\in\cM(B):(\exists k<2)\
                  (h_{kk}(x,x)=1\ \lor\ h_{kk}(y,y)=1)\}.
\end{equation}

\begin{lemma}\label{lem:onekill}
The family \((B,H)\) satisfies \st, and a selection by \(P(B,H)\) adds an uncountable antichain to \(K\).
\end{lemma}
\begin{proof}
Given a request, choose a diagonal piece that contains no prescribed \(1\). The independent set \(D\) of the request omits \(s\) or \(t\). In this piece require the diagonal entry for the omitted vertex to be \(1\). It lies outside the zero rectangles. In each piece the original zero rectangles restrict to good rectangles for \(A\). By Lemma~\ref{lem:transfer} the chosen piece can meet its extra requirement, and every other piece can meet the original request there, including the original \(1\) if present. Equation~\eqref{eq:grid} combines the answers. This proves \st\ and nonemptiness.

Every selected block gives a pair in \(K\). If the pairs for two selected blocks had union in \(K\), heredity and \eqref{eq:conflict} would give zeros at both indicated entries of both diagonal pieces. This contradicts \eqref{eq:taskone}. There are uncountably many selected blocks.
\end{proof}

\subsection{Keeping a product available}\label{sub:two}

Here the input consists of a nonempty finite independent \(C\), the family \(K\), and a separated sequence of nonempty finite sets \(x_\alpha\in H_C\), for \(\alpha<\om\), such that for distinct \(\alpha,\beta\)
\begin{equation}\label{eq:bad}
       \{\alpha,\beta\}\in K\quad\Longrightarrow\quad
                        x_\alpha\cup x_\beta\notin H_C .
\end{equation}
Thin to a common size and apply Lemma~\ref{lem:complete}, retaining the original indices. Write \(A=(a_\alpha:\alpha\in\Gamma)\) for the uniform completion and \(X_t\) for the fixed positions of \(x_\alpha\cap D_t\) in \(a_\alpha\), for \(t\in C\). Each \(X_t\) is good for \(t\).

For \(u\in K\) with \(u\subseteq\Gamma\), a \emph{transversal} chooses one point
\[
       y_\alpha\in Y_\alpha
         :=a_\alpha\cap\bigcup_{v\in Z_C}D_v
                  \qquad(\alpha\in u)
\]
so that any two chosen points in the same domain have color \(0\). All positions of the completed block are eligible if their domain belongs to \(Z_C\). Each \(Y_\alpha\) is finite and nonempty. Test whether
\begin{equation}\label{eq:tail}
 \exists\gamma<\om\ \ \forall u\in K\quad
       \bigl(u\subseteq\Gamma\setminus\gamma
                  \ \Longrightarrow\ u\text{ has a transversal}\bigr).
\end{equation}
If so, use trivial forcing. The witnesses \(\Gamma,A,\gamma\) will be used in Section~\ref{sec:arbitrary}.

Suppose \eqref{eq:tail} fails. There are conditions without transversals arbitrarily far out in \(\Gamma\). Such conditions have at least two members. At each countable step the previously used indices are bounded, so we can choose \(\om\) successively separated such conditions and then thin to a common size \(m\ge2\). On every uncountable tail two of them are compatible by ccc. Recursion now produces \(\om\) successive groups
\begin{equation}\label{eq:halves}
 u^0<u^1,\qquad |u^0|=|u^1|=m,\qquad u^0\cup u^1\in K,
\end{equation}
where neither half has a transversal. We only ask for compatibility between the two halves of each group.

For each group concatenate its \(2m\) completed blocks in order. Thin to a uniform candidate \(B\) by Lemma~\ref{lem:grid} and countability of types. For an allowed matrix \(h\) of \(B\) impose the requirement
\begin{equation}\label{eq:diagonal}
   (\exists k<2m)(\forall t\in C)\qquad
               h_{kk}\rest(X_t\times X_t)\equiv0 .
\end{equation}
Let \(H\) be the set of matrices in \(\cM(B)\) satisfying \eqref{eq:diagonal}.

\begin{lemma}[Two halves]\label{lem:two}
The family \((B,H)\) satisfies \st. A selection by \(P(B,H)\) adds an uncountable antichain to \(K\).
\end{lemma}

\begin{proof}
Fix a request \(D,(I_v,J_v)_{v\in D},E\) on \(B\). Let \(I_{v,i}\) and \(J_{v,i}\) be the positions belonging to constituent \(i\), translated to the coordinates of \(A\). In piece \(i,j\) the prescribed zeros are precisely
\[
                    U_{ij}=\bigcup_{v\in D}I_{v,i}\times J_{v,j}.
\]
Both sides are good in \(A\), since each constituent has the same type as \(A\).

Choose a representative group from \(B\). Select a half of this group such that none of its diagonal pieces contains the possible extra cell of \(E\). This is possible because the half index sets are disjoint. If every constituent \(k\) in that half had \(I_{v,k}\ne\varnothing\) for some \(v\in D\cap Z_C\), choose a row point from such a set for each \(k\). The points lie in the corresponding \(Y_\alpha\)'s. Any two of them in the same domain \(D_v\) come from the single set \(I_v\) in the representative large block and hence have color \(0\). This would be a transversal of the half. Therefore there is a position \(k\) in the chosen half with
\begin{equation}\label{eq:miss}
                    I_{v,k}=\varnothing\qquad(v\in D\cap Z_C).
\end{equation}
This conclusion concerns the fixed positions in the request, so the same \(k\) works for the crossing matrix being constructed.

Even if \(J_{v,k}\) is nonempty, \eqref{eq:miss} removes every cell of its rectangle in \(U_{kk}\) for \(v\in D\cap Z_C\). The full zero region needed in the chosen diagonal piece is consequently
\begin{equation}\label{eq:merge}
 U_{kk}\cup\bigcup_{t\in C}X_t\times X_t
 =
 \bigcup_{v\in D\setminus Z_C} I_{v,k}\times J_{v,k}
 \ \cup\ \bigcup_{t\in C}X_t\times X_t .
\end{equation}
The two index sets on the right are disjoint. By the definition of \(Z_C\), no vertex of \(D\setminus Z_C\) has an edge to \(C\). Thus their union is independent. Each vertex contributes just one rectangle with good sides, and there is no prescribed \(1\) in this piece. Lemma~\ref{lem:transfer} gives an allowed matrix vanishing on \eqref{eq:merge}.

For every other \(i,j\), apply the same transfer lemma to \(U_{ij}\), retaining the extra cell if it is there. In particular all the original requirements in pieces \(i,k\) and \(k,j\) with \(i,j\ne k\) are retained. Lemma~\ref{lem:grid} combines the matrices and gives a member of \(H\) meeting the request. Taking the empty request gives \(H\ne\varnothing\).

Associate each selected large block with its condition \(u^0\cup u^1\) of \(K\). For two selected blocks, \eqref{eq:diagonal} makes the original \(x_\alpha,x_\beta\) at a common position \(k\) compatible in \(H_C\). By \eqref{eq:bad}, \(\{\alpha,\beta\}\notin K\). Heredity rules out the union of the two associated conditions. This gives the antichain.
\end{proof}

\begin{example}[Why two halves are used]\label{ex:two}
Take one domain and a two-point block \(x<y\) of internal color \(1\), with original position \(x\). Allow all matrices having at most one zero. This satisfies \st, since every good side has at most one point. Take two such blocks with all crossings of color \(1\), so the two blocks have no transversal. Suppose this single group of two blocks were used in \eqref{eq:diagonal}. Require \(h_{11}(y,y)=0\) and prescribe \(h_{00}(x,x)=1\). The first requirement forces \(h_{11}(x,x)=1\). Neither diagonal piece can now witness \eqref{eq:diagonal}.

There is also a reason to allow added points in a transversal. If instead the crossing of each successive pair is zero just at \((y,y)\), choosing \(y\) everywhere gives a transversal, whereas choosing only from the original positions fails on any pair. For any number of these blocks the set of all \(y\)-positions is good. Using it on both sides forces \(h_{kk}(y,y)=0\) and hence \(h_{kk}(x,x)=1\) for every \(k\). The test using only original positions would incorrectly send this family to the matrix construction.
\end{example}

\subsection{Bookkeeping and the final stage}\label{sub:book}

Work in \(L\) and build \((\PP_\beta,\dot\QQ_\beta:\beta<\otw)\) with finite supports. Write \(V_\beta=L[G_\beta]\), and use the union of the record sequences at limits. The input at a stage is a code for data as in Section~\ref{sub:one} or \ref{sub:two}. In \(V_\beta\) check all input hypotheses, including the ccc of \(K\). For an invalid input take trivial forcing. For a valid one perform the indicated procedure in \(V_\beta\), with the trivial step in case \eqref{eq:tail} holds. Use the forcing maximum principle to choose names for the decisions and witnesses. The top condition need not decide the branch taken. At each nontrivial step append the selected record with its prescribed set of matrices.

Inductively, every \(\PP_\beta\) is ccc, the structural conditions and \((\res)\) hold, and all records satisfy \st. Indeed, at a proper stage there are at most \(\om\) records, so completion is available. Lemmas~\ref{lem:onekill} and \ref{lem:two} give the matrix requirement for a new record. The verification of \st\ for a given record concerns its fixed type and finite matrices. The finite requests are absolute, even when \(N\) is infinite. Lemma~\ref{lem:one} and Propositions~\ref{prop:succ} and \ref{prop:limit} give the chain condition and realization.

Here are the size and scheduling details. Every factor has size at most \(\om\). For \(\delta<\otw\) the forcing \(\PP_\delta\) has a dense set of size at most \(\om\). At a successor choose a name for an enumeration of the factor of length \(\om\), with repetitions. Strengthen the first coordinate to decide an index for the second coordinate, then strengthen within the previous dense set. At a limit use the union of the earlier dense sets, since supports are finite.

Using fixed bijections in \(L\), each input can be coded by a subset of \(\om\). A nice name over the dense set consists of \(\om\) antichains, each countable. Thus at every proper stage there are at most \(2^{\om}=\otw\) such names in \(L\). In advance assign a distinct stage \(\beta\ge\delta\) to every pair \((\delta,\xi)\in\otw\times\otw\), by recursion in order type \(\otw\). When \(\PP_\delta\) has been constructed, enumerate these names with repetitions and use the \(\xi\)-th at its assigned stage. Unassigned stages may be trivial.

\begin{lemma}\label{lem:final}
In \(M_0=V_{\otw}\) no vertex is marked. Every input valid in \(M_0\) was processed as valid at a proper stage, and that stage did not add an uncountable antichain to its \(K\).
\end{lemma}
\begin{proof}
A nice name for a subset of \(\om\) at the final stage uses at most \(\om\) conditions by ccc. The union of their finite supports is bounded below \(\otw\). Thus the set belongs to some \(V_\delta\), and can be renamed over the chosen dense set there. This applies both to inputs and to block families.

For any uniform family in \(M_0\), its type and any fixed finite request are already present at a proper stage containing the family. Proposition~\ref{prop:transfer}(iii) there supplies an actual pair of rows meeting the request. This fact persists to \(M_0\), so Corollary~\ref{cor:ground} applies there. In particular no final-stage completion assumption is needed.

For a final input, use its earlier name as above. If \(K\) had failed ccc when processed, a witnessing antichain would persist, because \(\om\) is preserved and compatibility in this fixed family is tested by finite unions. The other input tests are absolute on the fixed data. The same persistence argument excludes an antichain added by a selection.
\end{proof}

\section{Arbitrary ccc extensions}\label{sec:arbitrary}

We finish the proof of Theorem~\ref{thm:prep}. From now on work in \(M_0\). The poset \(\QQ\) in a potential counterexample may have any set size. Given a sequence \((q_\alpha:\alpha<\om)\) in \(\QQ\), form the code
\begin{equation}\label{eq:code}
 K_q=\{u\in\finset{\om}:\exists q\in\QQ\
                    \forall\alpha\in u\ (q\le q_\alpha)\}.
\end{equation}

\begin{lemma}\label{lem:code}
If \(\QQ\) is ccc, then \(K_q\) is hereditary, contains the singletons and is ccc in reverse inclusion. In a generic extension, every finite subset of \(\{\alpha:q_\alpha\in G\}\) belongs to \(K_q\).
\end{lemma}
\begin{proof}
The first two assertions are immediate. Choose a common extension \(q_u\) for each \(u\in K_q\). If \(q_u,q_v\) are compatible then \(u\cup v\in K_q\). Thus an uncountable antichain in \(K_q\) would give one in \(\QQ\). For the last assertion use directedness of \(G\). The finite set of indices and the common extension are ground-model objects.
\end{proof}

The proof needs only the implication from compatibility of the chosen extensions to membership of the union. There is no requirement that the choices preserve compatibility in the other direction.

\subsection{Exclusion of adjacent marks}

If a ccc forcing can make \(B_s\) and \(B_t\) true for \(s\perp t\), restrict it below a condition forcing both and choose names for the witnessing sets. Recursively take separated pairs \(\{\xi_\alpha,\eta_\alpha\}\) and a single \(q_\alpha\) forcing the two points into the respective sets. At each step the two sets are forced unbounded, so both points can be decided above all those previously chosen. A common extension of \(q_\alpha,q_\beta\) forces the two same-domain pairs to have color \(0\). Their colors are already fixed. Hence \eqref{eq:conflict} holds for \(K_q\). By Lemma~\ref{lem:code} this is a valid first input. Lemma~\ref{lem:onekill} contradicts Lemma~\ref{lem:final}, proving~\textup{(I)}.

\subsection{Preservation of the required products}

Suppose, towards failure of~\textup{(II)}, that a ccc forcing \(\QQ\) forces that \(H_C\) has an uncountable antichain but no vertex of \(Z_C\) is marked. We have restricted below a condition deciding the finite set \(C\) and forcing the counterexample. In the extension take an uncountable \(\Delta\)-system in the antichain and delete the common root. The petals still form an antichain. If two were compatible, the root could be added back because compatibility checks only pairs of points in the same domain. Thin the petals to a separated family of nonempty blocks of a common size.

Fix a name \(\dot{\cA}\) forced to be such a family. Back in \(M_0\) recursively choose \(q_\alpha\in\QQ\) and separated \(x_\alpha\in H_C\) with
\[
                         q_\alpha\Vdash x_\alpha\in\dot{\cA}.
\]
At each stage the top condition forces that a whole block lies above the previous countable bound. Some condition decides such a block. There is no demand that the \(q_\alpha\)'s be decreasing. If \(\{\alpha,\beta\}\in K_q\) for distinct indices, a common extension forces the two different blocks into the antichain. The failure of their union to belong to \(H_C\) holds already in \(M_0\). This is \eqref{eq:bad}.

By Lemmas~\ref{lem:code} and \ref{lem:final}, the second input was processed and could not have resulted in the antichain of Lemma~\ref{lem:two}. Hence at that stage there were an uncountable \(\Gamma\), completed blocks \(a_\alpha\) and a bound \(\gamma\) witnessing \eqref{eq:tail} for this very \(K_q\). These witnesses still work in \(M_0\) and in the ccc extension under consideration. Indeed \(\Gamma\setminus\gamma\) stays uncountable, \(K_q\) is the fixed set used as input, and the choices on each of its finite members are finite data. Neither \(\QQ\) nor the sequence of conditions need have belonged to the earlier stage.

Apply Lemma~\ref{lem:hits} in \(M_0\) to the \(q_\alpha\)'s on \(\Gamma\setminus\gamma\). Work in a \(\QQ\)-extension in which
\[
            J=\{\alpha\in\Gamma\setminus\gamma:q_\alpha\in G\}
\]
is uncountable. By Lemma~\ref{lem:code} we have \(\finset{J}\subseteq K_q\). Consider the compact product of the finite nonempty discrete spaces
\[
                        \prod_{\alpha\in J}Y_\alpha,
           \qquad Y_\alpha=a_\alpha\cap\bigcup_{v\in Z_C}D_v .
\]
For each pair of indices impose the closed condition that points in the same domain have color \(0\). Finitely many such conditions involve a finite \(u\subseteq J\). By \eqref{eq:tail} a transversal on \(u\) exists and extends arbitrarily to the remaining coordinates. Compactness gives a simultaneous choice on \(J\).

The blocks are disjoint, so the chosen points are distinct. Since \(Z_C\) is countable, some \(D_v\), \(v\in Z_C\), contains uncountably many of them. They witness \(B_v\), contrary to the assertion forced by \(\QQ\). This proves~\textup{(II)} and completes the proof of Theorem~\ref{thm:prep}. \hfill\(\square\)

\appendix
\section{A finite test for the chain condition}\label{sec:criterion}

At a stage with at most \(\om\) records one can characterize the ccc of a fixed product using a weaker test than \st. Throughout this appendix assume (R1)--(R3) and \((\res)\). We first need the full collection of matrices of each record to occur arbitrarily far out.

\begin{lemma}\label{lem:tailreal}
For every record \(F\), every \(h\in R_F\), and every \(\gamma<\om\), there are \(f<g\) in \(F\) above \(\gamma\) with \(\pi[f,g]=h\).
\end{lemma}
\begin{proof}
Write \(F=(f_\alpha:\alpha<\om)\) in order. For each \(i<n_F\) and each record column \(V\subsetneq F_i\) define \(b_{i,V}:\om\to\om\) by
\[
                      V(\xi)=F_i(b_{i,V}(\xi)).
\]
By (R1) we have \(b_{i,V}(\xi)>\xi\). Any countable family of such maps has arbitrarily high common closure points. Indeed, above a prescribed bound choose a strictly increasing sequence \((\delta_n:n<\omega)\) with \(b[\delta_n]\subseteq\delta_{n+1}\) for each map in the family. Then \(\delta=\sup_n\delta_n<\om\) satisfies \(b[\delta]\subseteq\delta\). Also \(b(\xi)>\delta\) for \(\xi\ge\delta\), so \(\delta\) misses every range.

Index all the maps by distinct ordinals below \(\om\). Choose \(\alpha_\xi>\xi\) successively above \(\gamma\) and all earlier choices, missing the ranges of maps indexed at most \(\xi\). In \(A=(f_{\alpha_\xi}:\xi<\om)\), each column lies later than its \(F\)-column and meets all its proper subcolumns countably. Incomparable columns give only countable intersections. Thus the relevant records are \(F\) itself and earlier records containing an \(F\)-column in one of their columns. Strict displacement for those columns follows from the corresponding inequalities for \(F\), and all the copy lists are inherited. The record \(F\) imposes its own restriction on the full square, while all earlier restrictions are already satisfied by every member of \(R_F\) by (R2). Hence \(A\) is a candidate with \(\cM(A)=R_F\). Apply \((\res)\) to \(A\).
\end{proof}

Fix a nonempty finite \(C\subseteq N\). The following argument does not use independence of \(C\). For a record \(F\) a pattern \(P=(P_t:t\in C)\) consists of sets of positions good for the respective vertices. Write
\[
   f\langle P\rangle=\bigcup_{t\in C}f[P_t],\qquad
   P\longrightarrow_F Q\ \Longleftrightarrow\
    \exists h\in R_F\ \ \forall t\in C\quad
                           h\rest(P_t\times Q_t)\equiv0 .
\]

\begin{proposition}\label{prop:criterion}
The product \(H_C\) is ccc if and only if \(\longrightarrow_F\) is reflexive and symmetric for every record \(F\).
\end{proposition}
\begin{proof}
Suppose \(H_C\) is ccc. Two compatible terms in the sequence \(f\langle P\rangle\), \(f\in F\), give a witness for \(P\longrightarrow_F P\) by (R3). Given a witness \(h\) to \(P\longrightarrow_F Q\), use Lemma~\ref{lem:tailreal} recursively to obtain
\[
       f_\alpha<g_\alpha<f_\beta<g_\beta\quad(\alpha<\beta),
       \qquad \pi[f_\alpha,g_\alpha]=h .
\]
Then \(f_\alpha\langle P\rangle\cup g_\alpha\langle Q\rangle\in H_C\). Take two compatible terms with \(\alpha<\beta\). The middle crossing \(\pi[g_\alpha,f_\beta]\) witnesses \(Q\longrightarrow_F P\).

Conversely, suppose all the relations are reflexive and symmetric. From an uncountable antichain, remove the root of a \(\Delta\)-system and thin to separated equal-sized nonempty petals as in Corollary~\ref{cor:ground}. Complete them by Lemma~\ref{lem:complete} to a candidate \(A\), writing \(X_t\) for the fixed positions of the petal in \(D_t\). We seek \(h\in\cM(A)\) vanishing on \(\bigcup_{t\in C}X_t\times X_t\).

For a maximal triple \((F,K,L)\) pull the sets \(X_t\) back along \(K,L\) to obtain patterns \(P,Q\) as in Lemma~\ref{lem:transfer}. If \(K=L\), reflexivity suffices. If \(K<L\), the internal crossing \(\pi[a[K],a[L]]\) for any \(a\in A\) belongs to \(R_F\) and witnesses \(P\longrightarrow_F Q\), since the original petal is a condition. If \(L<K\), the reverse crossing witnesses \(Q\longrightarrow_F P\), and symmetry applies. These cases exhaust the possibilities by separation within \(F\). Combine the witnesses by Lemma~\ref{lem:max} and put zeros on all free cells. Now \((\res)\) gives two compatible petals, a contradiction.
\end{proof}

\begin{corollary}\label{cor:diag}
For each \(t\) we have
\[
    \neg B_t\quad\Longleftrightarrow\quad
    \forall F\in\cR\ \forall i<n_F\
      \bigl(F_i\subseteq D_t\ \longrightarrow\ \exists h\in R_F\ h(i,i)=1\bigr).
\]
\end{corollary}
\begin{proof}
In the absence of a mark each indicated column has a pair of color \(1\), so use (R3). Conversely, complete the singletons of a putative witness to \(B_t\) with original position \(j\). We can prescribe \(1\) at \((j,j)\) if it is free. If a maximal triple \((F,K,L)\) covers it, then the two copies meet and \(K=L\). Write \(K(i)=j\), so \(F_i\subseteq D_t\) by uniformity. Use the matrix furnished by the right-hand side on this triple. In both cases fill all other maximal rectangles by any allowed choices. Lemma~\ref{lem:max} and \((\res)\) give a pair of original points of color \(1\).
\end{proof}

\begin{example}\label{ex:weaker}
In one domain take two positions \(0,1\) of internal color \(1\). Allow exactly the matrices with \(h(0,1)=1\). Every request with identical left and right sets can be met, including its optional extra \(1\), since a good set has at most one element. But \(\{1\}\longrightarrow_F\{0\}\) and the reverse arrow fails. If instead both off-diagonal entries must be \(1\), reflexivity and symmetry hold and \st\ still fails. Finally, put the two positions in different domains of two nonadjacent vertices \(s,t\), and require \(h(0,0)=1\) or \(h(1,1)=1\). Each single-domain test succeeds, whereas the pattern using both positions has no arrow to itself. Thus a test for the individual factors would miss precisely the kind of product obstruction relevant to Lemma~\ref{lem:stop}.

These examples can be realized as first records. In the single domain, the strong coloring on singletons supplies pairs of color \(1\) above any bound. In different domains take separated pairs and thin to a constant internal color. In either case pass to successor indices for displacement from the virtual column and apply Lemma~\ref{lem:one} and Proposition~\ref{prop:succ} with the indicated matrices. Those results did not require \st.
\end{example}

\section{Pairwise compatibility and finite common extensions}\label{sec:pairwise}

There is a reason to record all finite common extensions in \eqref{eq:code}. Even when \(\QQ\) is ccc, the finite sets of indices whose corresponding conditions are pairwise compatible can fail the ccc in reverse inclusion.

Work with the initial strong coloring in \(L\). Let \(P_i\) consist of finite sets all of whose pairs have color \(i\), for \(i<2\), ordered by reverse inclusion. Each is ccc by removing the common root and realizing a constant crossing matrix on two petals. Their product has the antichain \((p_\alpha,r_\alpha)_{\alpha<\om}\), where \(p_\alpha=\{\alpha\}\in P_0\) and \(r_\alpha=\{\alpha\}\in P_1\).

Take three components \(P_0,P_1,\{\mathbf1\}\). A condition of \(\QQ\) chooses a nonempty subset of the components and one condition in each chosen component. An extension may drop components, keeping at least one, and must strengthen every retained entry. The single-component conditions form a dense finite disjoint sum of ccc posets, so \(\QQ\) is ccc. For the sequence indexed by \(\om\times 3\), take the following terms at each \(\alpha\). Dashes indicate omitted components.
\[
 a_\alpha=(p_\alpha,r_\alpha,-),\qquad
 b_\alpha=(p_\alpha,-,\mathbf1),\qquad
 c_\alpha=(-,r_\alpha,\mathbf1).
\]
Each triple is pairwise compatible and has no common extension. If the union of two different triples were pairwise compatible, compatibility of \(a_\alpha,b_\beta\) would give compatibility in \(P_0\), and that of \(a_\alpha,c_\beta\) would give compatibility in \(P_1\). This contradicts the product antichain. The triples thus form an uncountable antichain in the pairwise version of the code.

\section*{Proof checking and AI assistance}
Selected combinatorial arguments were checked in Lean~4, including the maximal-rectangle construction, the two-half matrix argument and the finite-choice compactness step. The Lean development treats the set-theoretic realization and completion data as hypotheses in its transfer theorems. The forcing iteration and the interpretation over \(\ZFC\) are proved here by ordinary mathematical arguments. The author used OpenAI's ChatGPT and Codex in developing and checking the arguments, preparing the Lean proofs, and drafting and revising the manuscript.

\end{document}